\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage[a4paper,textwidth=151mm,textheight=231mm,centering]{geometry}
\usepackage{xcolor,enumitem,needspace}
\setlist{itemsep=1pt,topsep=4pt,leftmargin=2em}

\usepackage{etoolbox}
\setlist[enumerate]{label=\textup{(\arabic*)}}
\definecolor{ink}{HTML}{174965}
\usepackage[colorlinks,allcolors=ink]{hyperref}

\date{{\large Márton Hraboczki}\\[3pt]December 31, 2026}
\makeatletter
\def\@maketitle{%
  \thispagestyle{plain}
  \begingroup\centering
  {\fontsize{17}{21}\selectfont\bfseries\@title\par}
  \vskip 9pt
  {\normalsize\@date\par}
  \endgroup\vskip 14pt}
\def\ps@paper{\ps@plain
  \def\@evenhead{\normalfont\scriptsize\hfil\leftmark{}{}\hfil}%
  \def\@oddhead{\normalfont\scriptsize\hfil\rightmark{}{}\hfil}%
  \let\@mkboth\markboth}
\def\l@section{\@tocline{1}{0pt}{1pc}{2.25em}{}}
\renewcommand{\tocsection}[3]{%
  \makebox[1.45em][r]{\@ifnotempty{#2}{#2.}}\hspace{.8em}#3}
\renewcommand{\@secnumfont}{\bfseries}
\renewcommand{\section}{\@startsection{section}{1}{\z@}
  {-31pt plus -4pt minus -3pt}{12pt plus 2pt}
  {\normalfont\fontsize{14.8}{18}\selectfont\bfseries\raggedright}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}
  {-24pt plus -3pt minus -2pt}{8pt}
  {\normalfont\fontsize{13}{16}\selectfont\bfseries\raggedright}}
\makeatother
\newcommand{\minorhead}[1]{%
  \par\addvspace{17pt plus 2pt minus 1pt}%
  {\normalfont\large\itshape\raggedright
   \noindent #1\par}\nobreak\vspace{5pt}\noindent\ignorespaces}
\newenvironment{summarytext}
  {\par\begingroup\leftskip=1em\rightskip=1em
   \noindent\textbf{Abstract}\par\nobreak\vspace{4pt}\noindent\ignorespaces}
  {\par\vspace{11pt}\noindent\normalsize\textbf{AI disclosure}\par\nobreak\vspace{3pt}
   \noindent \AIStatement\par\endgroup}
\newtheoremstyle{result}{12pt}{7pt}{\itshape}{}{\bfseries}{}{\newline}{\thmname{#1}\thmnumber{ #2}\thmnote{\hspace{.8em}\bfseries #3}}
\newtheoremstyle{concept}{12pt}{7pt}{\normalfont}{}{\bfseries}{}{\newline}{\thmname{#1}\thmnumber{ #2}\thmnote{\hspace{.8em}\bfseries #3}}
\theoremstyle{result}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{concept}
\newtheorem{defn}[thm]{Definition}
\newtheorem{rem}[thm]{Remark}
\newtheorem{ques}[thm]{Question}

\theoremstyle{result}
\newtheorem{main}{Theorem}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\newcommand{\res}{\mathbin{\upharpoonright}}
\newcommand{\crit}{\operatorname{crit}}
\newcommand{\cf}{\operatorname{cf}}
\newcommand{\Pow}{\mathcal P}
\newcommand{\ZFC}{\mathsf{ZFC}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\forces}{\Vdash}
\allowdisplaybreaks
\pretocmd{\section}{\Needspace{10\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{9\baselineskip}}{}{}
\pretocmd{\minorhead}{\Needspace{5.5\baselineskip}}{}{}
\AtBeginEnvironment{thebibliography}{\raggedright}
\newcommand{\markresult}[1]{\BeforeBeginEnvironment{#1}{\Needspace{5.7\baselineskip}}}
\forcsvlist{\markresult}{defn,lem,thm,prop,cor,ques,rem,main}
\BeforeBeginEnvironment{proof}{\Needspace{4.4\baselineskip}}
\newcommand{\Ord}{\mathrm{Ord}}
\newcommand{\Add}{\operatorname{Add}}

\newcommand{\Fr}{\operatorname{FRESH}}
\newcommand{\PP}{\mathbb P}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\RO}{\operatorname{RO}}
\newcommand{\Reg}{\operatorname{Reg}}
\newcommand{\dom}{\operatorname{dom}}
\newcommand{\GCH}{\mathsf{GCH}}
\newcommand{\Coll}{\operatorname{Coll}}
\newcommand{\fin}{\mathrm{fin}}

\newcommand{\otp}{\operatorname{otp}}
\newcommand{\acc}{\operatorname{acc}}
\newcommand{\AD}{\mathsf{AD}}
\newcommand{\AIStatement}{The proofs and the manuscript were developed using GPT-6.3. Claude was used for
critical review and local corrections.}
\newcommand{\metadata}[2]{%
\begingroup\small\leftskip=1em\rightskip=1em
\par\addvspace{11pt}\noindent\textit{MSC 2020.} #1\par
\smallskip\noindent\textit{Keywords.} #2\par
\endgroup}
\newcommand{\frontcontents}{%
\pdfbookmark[1]{Contents}{contents}
\begingroup\fontsize{10}{11.4}\selectfont
\hypersetup{linkcolor=black}\tableofcontents\endgroup
\clearpage}
\newcommand{\step}[1]{\par\Needspace{3.1\baselineskip}\addvspace{5pt}%
\noindent\emph{#1.}\enspace\ignorespaces}
\hypersetup{bookmarksdepth=2,bookmarksopen=true,bookmarksopenlevel=1,
pdflang={en}}

\hypersetup{pdftitle={Fresh function spectra and Easton closure},
  pdfsubject={Forcing and singular cardinals},
  pdfkeywords={Fresh functions, Easton closure, square, reduced products, strong compactness}}
\begin{document}
\title{Fresh function spectra and Easton closure}
\maketitle
\markboth{Fresh function spectra and Easton closure}{Fresh function spectra and Easton closure}

\begin{summarytext}
Fischer, Koelbing and Wohofsky conjectured that under GCH the fresh
function spectrum of every cardinal-preserving forcing is Easton closed.
We give counterexamples in $L$. Under GCH and $\square_{\aleph_\omega}$,
every subset of $\{\aleph_n:n<\omega\}$ is the exact spectrum of
a forcing preserving cardinals, cofinalities and GCH. If $\aleph_0$
is omitted, the forcing adds no countable sequences of ordinals.
At a singular cardinal $\Lambda$ of cofinality $\delta$, assuming
$2^\Lambda=\Lambda^+$, closure holds whenever the square of the forcing
adds no $\delta$-sequences of ordinals. Under GCH, closure at
$\aleph_\omega$ for all cardinal-preserving forcings adding no countable
sequences implies $\AD^{L(\mathbb R)}$ and is consistent relative to a
strongly compact cardinal with GCH. A second construction, using a
reduced product, realizes spectra along longer sequences of regular
cardinals.
\end{summarytext}
\metadata{Primary 03E35. Secondary 03E04, 03E40, 03E55.}
{Fresh functions, Easton closure, square, reduced products, \mbox{strong compactness}.}
\frontcontents
\section{Introduction}

Suppose a forcing adds a new subset of each $\aleph_{n+1}$, all of
whose proper initial segments belong to the ground model. Must some
new function on $\aleph_{\omega+1}$ have the same approximation
property? For the full product adding one Cohen subset at each of these
cardinals, the answer under GCH is yes. In fact the extension contains
a Cohen subset of the successor itself. We shall thin the product so
that all the coordinate generics survive while every candidate at the
successor is ruled out by a chain condition.

Let $B$ be a set forcing extension of $K$. A function $f:\theta\to\Ord$
in $B$ is \emph{fresh over $K$} if $f\notin K$ but
$f\res\alpha\in K$ for every $\alpha<\theta$. Write
\[
  \Fr(K,B)=\{\theta\in\Reg^K:\text{some } f:\theta\to\Ord
                                \text{ in } B\text{ is fresh over }K\}.
\]
Lengths are infinite regular cardinals of the ground, even after
a collapse. We use the spectrum for a given generic as in
\cite[Section 4]{FKW}. Definition 1.2 there takes the union over
generics. We allow trivial forcing for the empty spectrum.

A set of regular cardinals is \emph{Easton closed} if it contains
the successor of each singular limit point and every regular non-Mahlo
limit point. Under GCH the spectrum of an Easton product of Cohen
orders is the Easton closure of the coordinate set
\cite[Definition 4.8 and Theorem 4.24]{FKW}. Conjecture 4.26 there
asserts Easton closure for all cardinal-preserving forcings under GCH.

\begin{main}[Realization in a fixed ground]\label{main:real}
Assume GCH and $\square_{\aleph_\omega}$. For each
$A\subseteq\{\aleph_n:n<\omega\}$ there is a forcing preserving
cardinals, cofinalities and GCH whose spectrum is $A$ for every
generic. If $\aleph_0\notin A$, the forcing adds no new countable
sequences of ordinals.
\end{main}

For an infinite list the forcing leaves each finite head of the Cohen
product unrestricted, so that every selected coordinate still adds
a fresh function. Coherence on the tails gives a chain condition
on the square of the forcing, excluding a fresh function at the
successor of the limit.

In particular, in $L$ one may take
$A=\{\aleph_{2n+2}:n<\omega\}$. This set omits the successor of its
singular limit. Thus Conjecture~4.26 fails in $L$, and all the
instances of Question~4.27 in \cite{FKW} have positive answers there.
Here we use Jensen's square theorem in $L$ \cite[Theorem 27.1]{Jech}.
The consistency of the conclusion for all $A$ follows already from
the consistency of $\ZFC$.

A related construction avoids any square assumption by changing the
ground once. This change allows us to prescribe spectra on longer lists.
\begin{main}[Simultaneous realization]\label{main:negative}
Assume GCH. There is a forcing extension $K$ preserving cardinals,
cofinalities and GCH in which the conclusion of Theorem~\ref{main:real}
holds. If $\chi$ is the least inaccessible of the original model, one
can choose $K$ so that every subset of
$\{\aleph_{\alpha+2}:\alpha<\chi\}$ in $K$ is also the exact spectrum
of a forcing preserving cardinals, cofinalities and GCH, for every generic.
\end{main}
This gives a partial answer to Question~4.28 of \cite{FKW}. The list
is unbounded and co-unbounded in $\chi$. We will see precisely where a
gap in the list is used at limit indices.

The counterexamples concern one of the two requirements in Easton
closure. For a singular $\Lambda$ put $\delta=\cf(\Lambda)$.
Say that \emph{closure at $\Lambda$} holds for $\PP$ over $V$ if in
each $\PP$-extension $B$,
\begin{equation}\label{eq:cl}
 \sup\bigl(\Fr(V,B)\cap\Lambda\bigr)=\Lambda
       \quad\Longrightarrow\quad
       (\Lambda^+)^V\in\Fr(V,B).
\end{equation}
The distinction between adding no new $\delta$-sequences and having
a square with that property is decisive.

\begin{main}\label{main:positive}
Assume $2^\Lambda=\Lambda^+$.
\begin{enumerate}
\item Closure at $\Lambda$ holds if $\PP\times\PP$ adds no new
$\delta$-sequences of ordinals. In particular it holds if every
descending sequence in $\PP$ of length at most $\delta$ has a lower
bound.
\item If $\Lambda^+$ carries a uniform $\delta^+$-complete ultrafilter,
closure holds for every $\PP$ adding no new $\delta$-sequences of
ordinals. This applies when there is a strongly compact cardinal
strictly between $\delta$ and $\Lambda$.
\item Starting from a strongly compact cardinal and GCH, for each
$1\le n<\omega$ there is a model of GCH in which closure holds at
every singular $\Lambda$ of cofinality $\delta<\aleph_n$ for every
forcing adding no new $\delta$-sequences of ordinals.
\end{enumerate}
\end{main}

In particular, under GCH countably closed forcing satisfies
\eqref{eq:cl} at every singular cardinal of countable cofinality.
None of the positive implications requires cardinal preservation.
Conversely, we prove in Section~\ref{sec:tower} that GCH and
$\square_\Lambda$ at \emph{any} singular $\Lambda$ yield a
cardinal-preserving counterexample adding no $\cf(\Lambda)$-sequences.
Consequently the assertion in part~(3), even restricted to $\aleph_\omega$
and cardinal-preserving forcings, implies $\AD^{L(\mathbb R)}$ by Steel's
theorem. Here $\AD^{L(\mathbb R)}$ means that the axiom of determinacy
holds in $L(\mathbb R)$.

There is also a concrete obstruction in the product of two copies
of a counterexample. Write $f<^*g$ if $f(i)<g(i)$ for all sufficiently
large $i<\delta$.

\begin{main}\label{main:square}
Suppose $2^\Lambda=\chi=\Lambda^+$, $\delta=\cf(\Lambda)<\Lambda$,
and $\langle\kappa_i:i<\delta\rangle$ is a strictly increasing
ground sequence of regular cardinals cofinal in $\Lambda$.
Suppose $\PP$ adds no new $\delta$-sequences of ordinals and forces
that $\chi$ is omitted while every $\kappa_i$ is a fresh length.
Densely many $p\in\PP$ have the following property. Below $(p,p)$
the square $\PP^2$ adds a function $g\in\prod_{i<\delta}\kappa_i$
such that
\[
             f<^*g\qquad\text{for every }f\in
                      \Bigl(\prod_{i<\delta}\kappa_i\Bigr)^V.
\]
Its range is not covered by any ground set of ground size $<\Lambda$.
If $0^\#$ does not exist in $V$, every such pair forces
\[
                   |\Lambda|\le\max\{|\delta|,\aleph_1\},
\]
with both sides computed in the square extension.
\end{main}
\subsection{Two ways to choose a common tail}

For a countable list of Cohen orders consider a descending sequence
of product conditions modulo finite changes. Allow a condition into
the new forcing if some member of the sequence extends it on a tail.
A finite head remains completely free, so its Cohen functions are
still added. To exclude a fresh function at the successor we arrange
that every large family of pairs of conditions has two compatible
members. The difficulty is to do this while keeping the successive
tails distributive.

Section~\ref{sec:tower} uses coherent clubs to build such a sequence
in the ground model. In Sections~\ref{sec:construction}
and~\ref{sec:ground} the sequence is supplied by a generic filter
for the reduced product. In that case the intermediate model has an
extremal description (Theorem~\ref{t:canonical}). The appendix
explains why a single Cohen subset of the successor cannot generate
this model. In particular, the forcing equivalence asserted in
\cite[Theorem 1.3, version 3]{GM} fails when interpreted as an
isomorphism of Boolean completions. The appendix is independent
of both realizations.

The positive results start with the reverse question. Given arbitrary
fresh functions, which of their simultaneous restrictions already
belong to the ground model? Section~\ref{sec:thread} recovers a
coherent family from the omission of the successor. Two realizations
of the family yield Theorem~\ref{main:square} by taking their first
disagreements. Section~\ref{sec:compact} uses compactness to find a
realization in the ground itself. Section~\ref{sec:sharp} gives
consistency and density bounds.

\section{A tower from square}\label{sec:tower}

We use $\square_\Lambda$ for Jensen's principle, with clubs of order
type at most $\Lambda$ at limit ordinals below $\Lambda^+$ and coherence
at accumulation points. The letter $\chi$ in this section denotes
$\Lambda^+$. The Cartesian square of an order $U$ is denoted by $U^2$.

\begin{thm}\label{t:tower}
Let $\Lambda$ be singular, $\delta=\cf(\Lambda)$ and
$2^\Lambda=\chi$. Suppose $\square_\Lambda$ holds.
\begin{enumerate}
\item If $\delta=\omega$, let $\langle\kappa_i:i<\omega\rangle$
be strictly increasing and cofinal in $\Lambda$, with each $\kappa_i$
uncountable regular and $2^{<\kappa_i}=\kappa_i$. There is an order
$U$ such that in every generic extension
\[
                  \Fr(V,V[G])=\{\kappa_i:i<\omega\}.
\]
It adds no ordinal sequences of length less than $\kappa_0$.
\item For arbitrary $\delta$, assuming GCH, there is an order $U$
adding no new $\delta$-sequences of ordinals for which closure at
$\Lambda$ fails in every generic extension.
\end{enumerate}
In both cases $|U|\le\chi$, all its positive finite powers are
$\chi$-c.c., and $U$ preserves cardinals and cofinalities, as well
as GCH if it holds.
\end{thm}

\minorhead{Setup for the proof}
For part~(2) choose regular cardinals $\kappa_i$ cofinal in $\Lambda$
with $\kappa_0>\delta$ and $\kappa_i>(\sup_{j<i}\kappa_j)^+$ for
$0<i<\delta$. There is room for each choice since $\Lambda$ is singular
and $i<\delta$. In part~(1) use the given list. In either case put
\[
 Q_i={}^{<\kappa_i}2,\qquad P^m=\prod_{i<m}Q_i,\qquad P=P^\delta,
\]
ordered by end extension at every coordinate. We have
$|Q_i|=\kappa_i$ by the arithmetic assumptions and
$|P^m|<\kappa_m$ for $m<\delta$. For finite nonzero $m$ the size is
$\kappa_{m-1}$, and for infinite $m$ use
$|P^m|\le 2^{\sup_{i<m}\kappa_i}$ and GCH. The cardinal $\Lambda$
is strong limit in both cases. Since $|P|\le 2^\Lambda$, fix a list
$\langle q_\xi:\xi<\chi\rangle$ covering $P$, and a bijection
$c:\Lambda\times\chi\to\chi$. Write $p\le^*q$ if
$p(i)\supseteq q(i)$ for all sufficiently large $i<\delta$.

\subsection{Coherence and guessing}
For a club $C$ in a limit ordinal write
$\acc(C)=\{\beta\in C:0<\beta=\sup(C\cap\beta)\}$.
By Rinot's theorem on square with built-in diamond
\cite[Definition 1.4 and Theorem D of the preprint]{Rinot}, there are pairs
$(C_\alpha,S_\alpha)$ for limit $\alpha<\chi$ such that
\begin{enumerate}
\item $C_\alpha$ is club in $\alpha$ of order type at most $\Lambda$
and $S_\alpha\subseteq\alpha$,
\item if $\beta\in\acc(C_\alpha)$ then
$(C_\beta,S_\beta)=(C_\alpha\cap\beta,S_\alpha\cap\beta)$,
\item given $X\subseteq\chi$, a club $D\subseteq\chi$ and an infinite
regular $\theta<\Lambda$, some $\alpha<\chi$ satisfies
\[
 C_\alpha\subseteq D,\qquad S_\alpha=X\cap\alpha,\qquad
 \cf(\alpha)=\theta,\qquad \sup\acc(C_\alpha)=\alpha .
\]
\end{enumerate}
In particular the last club has at least $\theta$ accumulation
points. We will use the successive accumulation points to meet
successive dense sets. At a limit of those points we need a bound
on a \emph{specified} tail, whereas the usual diagonal construction
would only give an eventual bound.

We construct a $\le^*$-decreasing sequence
$\langle p_\alpha:\alpha<\chi\rangle$ in $P$. Set
\[
 U_\alpha=\{p\in P:(\exists\beta<\alpha)\ p_\beta\le^*p\},
 \qquad U=\bigcup_{\alpha<\chi}U_\alpha
\]
with the actual product order. Each $U_\alpha$ is closed under
bounded changes and weakening. Whenever $p_\beta\le^* r$, replacing
the exceptional head of $p_\beta$ by the corresponding head of $r$
gives a condition below $r$ agreeing eventually with $p_\beta$.

For $|C_\alpha|<\Lambda$ let $n(\alpha)$ be least with
$|C_\alpha|<\kappa_{n(\alpha)}$. We require
\begin{equation}\label{eq:tail}
 \beta\in\acc(C_\alpha),\quad i\ge n(\alpha)
   \quad\Longrightarrow\quad p_\alpha(i)\supseteq p_\beta(i).
\end{equation}

\begin{lem}\label{l:diagonal}
If $\cf(\alpha)=\omega$ and $r\in U_\alpha$, there is $p\le r$
in $P$ with $p\le^*p_\gamma$ for all $\gamma<\alpha$.
\end{lem}
\begin{proof}
Choose $\alpha_k$ increasing to $\alpha$ with $p_{\alpha_0}\le^*r$.
By the head replacement just described choose
$r\ge r_0\ge r_1\ge\cdots$ with $r_k$ eventually equal to
$p_{\alpha_k}$. If $\delta=\omega$, put $p(i)=r_i(i)$.
For each $k$ this extends $r_k(i)$ whenever $i\ge k$.
For uncountable $\delta$ take the coordinatewise union of the
$r_k$, which exists by regularity of the $\kappa_i$.
\end{proof}

Start with the empty functions at stage zero and put
$p_{\alpha+1}=p_\alpha$. There are three cases at a limit.

\step{A short club with cofinal accumulation points}
If $|C_\alpha|<\Lambda$ and $\sup\acc(C_\alpha)=\alpha$, set
\[
 p_\alpha(i)=\bigcup_{\beta\in\acc(C_\alpha)}p_\beta(i)
                       \quad(i\ge n(\alpha))
\]
and use the empty string earlier. For $\beta<\gamma$ in
$\acc(C_\alpha)$ we have $\beta\in\acc(C_\gamma)$ and
$n(\gamma)\le n(\alpha)$. Thus \eqref{eq:tail} at $\gamma$ makes
the union a chain union of size less than $\kappa_i$. It supplies
\eqref{eq:tail} at $\alpha$ and an eventual bound by cofinality.

\step{A club of order type $\Lambda$}
Here $\cf(\alpha)=\delta$ and \eqref{eq:tail} is not required.
Such an $\alpha$ cannot be an accumulation point of a later club,
by coherence and the order type bound. For $\delta=\omega$ apply
Lemma~\ref{l:diagonal} with $r=p_0$. Otherwise choose
$\langle\alpha_j:j<\delta\rangle$ increasing and cofinal in $\alpha$.
Choose $e(j,k)<\delta$ witnessing $p_{\alpha_k}\le^*p_{\alpha_j}$
for $j<k$. Take a club $D\subseteq\delta$ of limit ordinals closed
under $e$. For $i<\delta$ let $d_i=\sup(D\cap(i+1))$ and put
\[
                  p_\alpha(i)=\bigcup_{j<d_i}p_{\alpha_j}(i).
\]
If $d_i>0$ then $d_i\in D$ and each relevant cutoff is less than
$d_i\le i$. The union is a chain union of size at most
$\delta<\kappa_i$. Since the $d_i$ tend to $\delta$, this is the
required eventual bound.

\step{Bounded accumulation points}
Now $\cf(\alpha)=\omega$ and $|C_\alpha|<\Lambda$.
Let $j=\otp(\acc(C_\alpha))$ and let $r^-$ be $p_\beta$ for the
last $\beta\in\acc(C_\alpha)$, or $p_0$ if the set is empty.
If possible choose
\[
 r\in U_\alpha,\qquad r\le r^-,\qquad
 r=q_\xi\text{ for some }\xi<\alpha\text{ with }c(j,\xi)\in S_\alpha .
\]
Otherwise put $r=r^-$. Apply Lemma~\ref{l:diagonal} to $r$ to obtain
$p_\alpha$. When $\beta$ exists,
$\acc(C_\alpha)=\acc(C_\beta)\cup\{\beta\}$.
Thus $p_\alpha\le p_\beta$ and \eqref{eq:tail} at $\beta$ give
\eqref{eq:tail} at $\alpha$. This finishes the recursion.

\subsection{Distributivity on every tail}

Write $U[m]$ for the restrictions of the members of $U$ to
$[m,\delta)$. Bounded changes give an actual factorization
$U=P^m\times U[m]$ for every $m<\delta$. We write $s^\frown t$
for the union of a head and a tail.

\begin{lem}\label{l:dist}
The intersection of fewer than $\kappa_m$ dense open subsets of
$U[m]$ is dense. Thus $U[m]$ adds no new sequences of ordinals of
length less than $\kappa_m$.
\end{lem}
\begin{proof}
Fix $t\in U[m]$ and dense open sets $E_i$ for $i<\mu$, with
$\mu<\kappa_m$ an infinite cardinal. In $U$ let $B_0$ consist of
conditions whose tails extend $t$, and let $B_{i+1}$ consist of
conditions whose tails belong to $E_i$. Use the code
\[
 X=\{c(j,\xi):j\in\{0\}\cup\{i+1:i<\mu\},\ q_\xi\in B_j\}.
\]
There is a club $D$ of limit ordinals $\alpha<\chi$ with the following
properties.
\begin{enumerate}
\item $c[\Lambda\times\alpha]\subseteq\alpha$ and some
$\xi<\alpha$ has $q_\xi\in B_0\cap U_\alpha$,
\item for every $\beta<\alpha$ and $i<\mu$, some $\xi<\alpha$
has $q_\xi\in B_{i+1}\cap U_\alpha$ and $q_\xi\le p_\beta$.
\end{enumerate}
Indeed, fix witnesses in $U$ by density, including an index in the
tower certifying membership in $U$ for each witness. Take closure
points of the resulting choices and of $c$, using regularity of $\chi$.

Apply guessing to $X,D$ and a regular $\mu<\theta<\Lambda$, obtaining
$\alpha^*$. Enumerate the first $\mu+1$ points of $\acc(C_{\alpha^*})$
as $\langle\alpha_j:j\le\mu\rangle$. Coherence gives
\[
 \alpha_j\in D,\qquad S_{\alpha_j}=X\cap\alpha_j,\qquad
 \acc(C_{\alpha_j})=\{\alpha_k:k<j\}.
\]
At $\alpha_0$ and at $\alpha_{i+1}$ the third case of the recursion
therefore applied with indices $0$ and $i+1$. The witnesses from $D$
were available and their codes were visible. Thus $p_{\alpha_0}$ has
tail below $t$, and $p_{\alpha_{i+1}}$ has tail in $E_i$.

Finally $|C_{\alpha_\mu}|\le\mu$. Indeed, a well-ordered club with $\mu$
accumulation points is the union of at most $\mu$ countable intervals
and their endpoints. Hence $n(\alpha_\mu)\le m$ and
\eqref{eq:tail} gives a single tail extending all the ones just chosen.
Openness gives density of the intersection. For the last assertion
apply this to the sets deciding the successive entries of a name,
working below any condition forcing it to be a sequence of the
specified length.
\end{proof}

\subsection{Bounding antichains}

\begin{lem}\label{l:power}
If $U$ is $\chi$-c.c., so is every positive finite power of $U$.
This uses only the eventual decrease of the tower, closure under
bounded changes and the size bounds on the heads.
\end{lem}
\begin{proof}
For each of $\chi$ many $a$-tuples, $0<a<\omega$, choose one tower
member extending all its components beyond one cutoff $m$. There are
at most $\Lambda$ choices for the cutoff and the tuple of heads.
Thin to $\chi$ tuples with these data constant. Two of their tower
members have a common extension in $U$. Attach its tail to each of
the fixed heads to obtain a common extension of the two tuples.
\end{proof}

\Needspace{8\baselineskip}
\begin{lem}\label{l:cc}
The order $U$ is $\chi$-c.c.
\end{lem}
\begin{proof}
Fix a maximal antichain $Y$. We need a single tail which decides
enough about $Y$ even after an arbitrary bounded change. Let $E$ be
the set of $r\in U$ satisfying
\begin{equation}\label{eq:seal}
 \forall m<\delta\ \forall s\in P^m\ \exists s'\le s\ \exists y\in Y
 \qquad (s')^\frown(r\res[m,\delta))\le y .
\end{equation}
For fixed $m,s$ the requirement is dense open on $U[m]$ by
maximality. Intersect first over $s$ using $|P^m|<\kappa_m$ and
Lemma~\ref{l:dist}, then pull back to $U$ and intersect over $m$
using $\delta<\kappa_0$. This proves density of $E$.

Let $X=\{c(0,\xi):q_\xi\in E\}$. In a sufficiently large $H_\tau$
take elementary submodels $M$ of size $\Lambda$ containing the
construction, $Y,E,X$ and having $\Lambda\subseteq M$. The ordinals
$M\cap\chi$ include a club $D$, by taking a continuous elementary
chain of length $\chi$. These intersections are initial segments
since each ordinal below $\chi$ has size at most $\Lambda$.
Guess $X,D$ and let $\alpha$ be the first accumulation point of
the guessing club. Then $\acc(C_\alpha)=\varnothing$ and
$S_\alpha=X\cap\alpha$. Choose $M$ with $M\cap\chi=\alpha$.

By elementarity there are $\xi,\beta<\alpha$ with $q_\xi\in E$
and $p_\beta\le^*q_\xi$, and $c(0,\xi)<\alpha$. Thus the third
case chose a witness $r\in E\cap M$ and $p_\alpha\le r$. Indeed
every eligible code in $S_\alpha$ belongs to $X$, and its index
$\xi$ is below $\alpha$.

For $y'\in Y$ take $\gamma\ge\alpha$ with $p_\gamma\le^*y'$
and choose $m$ beyond which $p_\gamma$ extends both $y'$ and $r$.
The head $s=y'\res m$ belongs to $M$, since $P^m\in M$ has size
less than $\Lambda$. Apply \eqref{eq:seal} in $M$ to get $s'\le s$
and $y\in Y\cap M$. Then $(s')^\frown(p_\gamma\res[m,\delta))$
is below $y$ and $y'$. Thus $y'=y\in M$, proving $|Y|\le\Lambda$.
\end{proof}

\subsection{Computing the spectrum}

\begin{lem}[The product test]\label{l:producttest}
If $R^2$ is $\chi$-c.c., no regular ground cardinal $\theta\ge\chi$
is a fresh length for $R$.
\end{lem}
\begin{proof}
We recall the argument of \cite[Proposition 2.2]{FKW}.
Suppose a condition forces a name $\dot f$ to be fresh at $\theta$.
For each $\alpha<\theta$ strengthen it to decide the restriction to
$\alpha$. Let $\xi_\alpha\ge\alpha$ be the least undecided argument,
which exists since otherwise the function would be old. Choose two
further extensions deciding its value differently. Thin to $\theta$
many indices with $\xi_\alpha<\beta$ for successive retained indices
$\alpha<\beta$. The pairs form an antichain in $R^2$. At
$\xi_\alpha$ the earlier pair forces different values and the later
pair forces equal values.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{t:tower}]
The assertions about distributivity and finite powers follow from
Lemmas~\ref{l:dist}--\ref{l:cc}. Write the extension as
$V[G[m]][H_m]$, using the tail first and then $P^m$.
Every ordinal sequence of length $\tau<\kappa_m$ in this extension
belongs to $V[H_m]$. In the tail extension record, for each
$(s,\xi)\in P^m\times\tau$, the value forced at $\xi$ by $s$,
or an extra symbol if $s$ does not decide it. Below a condition
forcing totality this table determines the sequence in the generic
extension. Its code belongs to $V$ by Lemma~\ref{l:dist}.

In part~(1), for each infinite $\tau<\Lambda$ take $m$ least with $\tau<\kappa_m$.
Then $|P^m|\le\tau$, so the range of every $\tau$-sequence is covered
by a ground set of size at most $\tau$, by counting possible values.
In part~(2) use this same range bound for the possibly infinite heads
from Lemma~\ref{l:card} below, whose proof concerns full products
alone. Hence no regular ground cardinal below $\Lambda$ changes
cofinality. The limit $\Lambda$ remains a cardinal of cofinality
$\delta$, and the $\chi$-chain condition handles all higher regular
cardinals. Under GCH the head calculations also give GCH below
$\Lambda$. For $\tau\ge\Lambda$, nice names for subsets of $\tau$
use at most $\Lambda$ conditions per entry and $|U|\le 2^\Lambda$,
giving at most $(2^\Lambda)^\tau=2^\tau$ names.

Each coordinate adds a Cohen function at $\kappa_i$ by factorization
at $i+1$. Its shorter restrictions are old by closure of $Q_i$ in
$V$. Lemma~\ref{l:producttest} excludes every regular length at or
above $\chi$, proving failure of closure. In part~(1), for a regular
$\theta<\Lambda$ off the list, take $m$ least with $\theta<\kappa_m$.
Now $|P^m|<\theta$. A function of length $\theta$ with old proper
restrictions belongs to $V[H_m]$ by the table argument. One condition
in $H_m$ decides unboundedly many of its restrictions, so their union
belongs to $V$. This proves exactness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:real}]
For infinitely many uncountable lengths use their increasing enumeration
in Theorem~\ref{t:tower}(1). For a finite list use the finite product
of the corresponding Cohen orders, including the trivial order for
the empty list. The argument with small heads still applies, using
the whole product above the last length. If $\omega$ is requested,
add one Cohen real at the end. At every larger regular length the
last countable factor puts a function with old proper restrictions
in the preceding extension by the same repeated-condition argument.
The countable factor preserves GCH by counting nice names.
\end{proof}

\section{Deleting a coordinate}\label{sec:construction}

In place of guessing a tower, take the full product and keep just
the generic information invariant under finite changes. Over this
intermediate model a set of ordinals can be recovered from the
reduced generic if it survives deletion of each single coordinate.
This observation lets us discard unwanted lengths one by one, even
for an uncountable list. The argument below for the preservation
properties of full products also completes the calculation for the
heads used in Theorem~\ref{t:tower}(2).

Work in $W\models\ZFC+\GCH$. Let
$\langle\kappa_j:j<\xi\rangle$ be a strictly increasing sequence of
uncountable regular cardinals. Write
\[
 Q_j=\Add(\kappa_j,1)^W,\qquad P^j=\prod_{i<j}Q_i,\qquad P=P^\xi .
\]
All products have full support. Conditions in $Q_j$ are partial
binary functions on $\kappa_j$ of size $<\kappa_j$. Stronger
conditions extend weaker ones. We require
\begin{equation}\tag{S}\label{smallhead}
                  |P^j|<\kappa_j\qquad (j<\xi).
\end{equation}
Let $D=P/\fin$ identify tuples agreeing off a finite set and order
their classes by extension off a finite set. The map $p\mapsto[p]$
is a projection, since finitely many exceptions can be repaired.
For $G$ generic for $P$ let $d$ be the induced $D$-generic and put
\[
       B=W[G],\qquad K=W[d],\qquad U=P/d=\{p\in P:[p]\in d\}.
\]
The quotient $U$ is ordered by actual coordinatewise extension.
We write $h_j$ for the union of the generic at coordinate $j$ and
$G_I$ for the projection to a ground set $I$ of coordinates.

\begin{thm}\label{t:sparse}
$W,K,B$ have the same cardinals and cofinalities and satisfy $\GCH$.
For every $J\subseteq\xi$ belonging to $K$,
\[
       \Fr\bigl(K,K[\langle h_j:j\in J\rangle]\bigr)
                 =\{\kappa_j:j\in J\}.
\]
Over $K$ the indicated model is obtained by a complete subalgebra
of $\RO(U)$, with the same conclusion for each of its generics.
Adding a Cohen real at the end adds exactly $\omega$ to this spectrum.
\end{thm}

\subsection{Heads and tails}
Let $\Sigma_j=\sup_{i<j}\kappa_i$. By \eqref{smallhead} and GCH,
$\Sigma_j,\ |j|<\kappa_j$ for $j<\xi$. Indeed
$|Q_i|=\kappa_i$ and $2^{|j|}\le |P^j|$. The tail starting at $j$
is $<\kappa_j$-closed over $W$.

\begin{lem}\label{l:head}
For $j<\xi$, every sequence of ordinals of length $<\kappa_j$ in $B$
belongs to $W[G_{<j}]$.
\end{lem}
\begin{proof}
Force first with the tail. A name over $P^j$ for such a sequence
can be given by a list of labelled antichains, one per entry.
By \eqref{smallhead} and regularity the list can be coded by fewer
than $\kappa_j$ ordinals, using a fixed enumeration of $P^j$.
Tail closure puts that code in $W$.
\end{proof}

We use decreasing sequences of product conditions in which step $i$
leaves coordinates below $i$ unchanged. Coordinate $\ell$ can change
at only $|\ell+1|<\kappa_\ell$ steps. Taking coordinatewise unions
at limits, including the final limit, therefore gives conditions.
We call this procedure fusion.

\begin{lem}\label{l:read}
For a nonzero limit $j\le\xi$ let $\dot f$ be a $P^j$-name for a
function from $\Sigma_j$ to the ordinals. Below any condition one
can find $q$ and a ground list of $P^i$-names $\tau_i$, $i<j$, with
\[
       q\forces \dot f\res\Sigma_i=\tau_i\qquad(i<j).
\]
For each $i$ the possible entries of $\tau_i$ are covered by one
ground set of size $<\kappa_i$.
\end{lem}
\begin{proof}
At step $i$ of a fusion let $u$ be the current head of length $i$.
Enumerate all pairs $(s,\eta)$ with $s\le u$ in $P^i$ and
$\eta<\Sigma_i$. There are fewer than $\kappa_i$ pairs. For each
pair strengthen $s$ and the current tail so as to decide $\dot f(\eta)$.
Record the strengthened head and the value. Retain only the strengthened
tail for the next pair, taking bounds at limits by tail closure.
For each $\eta$ the recorded heads are predense below $u$ and assign
equal values on overlaps since their tails have a common bound.
They give the desired name, with an arbitrary default away from $u$.
The number of entries recorded at this step is $<\kappa_i$.
\end{proof}

\begin{lem}\label{l:card}
Every intermediate model of $\ZFC$ between $W$ and $B$ has the
cardinals and cofinalities of $W$ and satisfies GCH.
\end{lem}
\begin{proof}
For an infinite cardinal $\mu$ of $W$ take $j$ least with
$\kappa_j>\mu$, or $j=\xi$ if none exists. By Lemma~\ref{l:head}
all $\mu$-sequences of ordinals in $B$ occur in $W[G_{<j}]$.
We bound their ranges by ground sets of size at most $\mu$ and count
names for subsets of $\mu$.

If $|P^j|\le\mu$, use the possible values at the individual arguments
and count nice names. Otherwise $j$ is a nonzero limit, since at a
successor $i+1$ we have $|P^{i+1}|=\kappa_i$. Consequently
\[
       \Sigma_j\le\mu<|P^j|\le 2^{\Sigma_j}=\Sigma_j^+,
\]
so $\mu=\Sigma_j$. Lemma~\ref{l:read} gives the range bound as a
union of at most $\mu$ sets each of size $<\mu$. For binary functions,
the name at step $i$ can be taken from at most
$2^{|P^i|\cdot|\Sigma_i|}\le\kappa_i$ possibilities. Thus
$\mu^{|j|}\le2^\mu=\mu^+$ ground lists suffice to read all subsets
of $\mu$, since the initial segments cover $\mu$.

The range bound rules out a cofinal map from a smaller cardinal
into any regular ground cardinal. Thus all regular ground cardinals
stay regular, and limit cardinals are preserved as suprema of
preserved cardinals. A drop in the cofinality of an ordinal would
induce a drop at its old cofinality by comparison with an old cofinal
map. The name count now yields GCH. The conclusions pass to intermediate models by inclusion.
\end{proof}

\subsection{The intersection argument}

For $j<\xi$ put $N_j=W[G_{\xi\setminus\{j\}}]$. Replacing a
coordinate by the trivial condition leaves the reduced class unchanged,
so $K\subseteq N_j$. Product independence gives $h_j\notin N_j$.

\begin{lem}\label{l:omit}
Let $\theta$ be infinite regular and $f:\theta\to\Ord$ in $B$
have all its proper initial segments in $K$. If $\theta\ne\kappa_j$,
then $f\in N_j$.
\end{lem}
\begin{proof}
For $\theta<\kappa_j$ use Lemma~\ref{l:head}. If $\theta>\kappa_j$,
view $B$ as an extension of $N_j$ by $Q_j$. For each $\alpha<\theta$
some generic condition decides $f\res\alpha$ for a fixed name.
One condition works unboundedly often by regularity and $|Q_j|<\theta$.
In $N_j$ the union of the initial segments decided by that condition
equals $f$. This last argument works for any factor of density $<\theta$.
\end{proof}

For a countable list the intersection of the extensions by the
successive tails is the reduced extension by Sakarovitch's
intersection theorem, as presented in \cite[Fact 2.11]{RYY}.
Here the projections drop finite heads, the directed limit identifies
tuples modulo finite changes and countable closure of the full
product gives the required distributivity. For longer lists the product
need not have the distributivity required for a system of that size.
Here we use the strict head bounds instead.

\begin{lem}[Intersection]\label{l:inter}
For $\xi>0$, every set of ordinals belonging to all $N_j$ belongs to $K$.
\end{lem}
\begin{proof}
\step{Choosing names simultaneously}
Fix $x\subseteq\beta$ in all $N_j$. Choose a $P$-name $\dot x$
and $p\in G$ forcing that for every $j$ this name is equal to a
name omitting $j$. This is a single set-sized assertion. For each
$j$ use the ground set of nice names for subsets of $\beta$ on the
complementary product, lifted to $P$. The truth lemma applies to
the list of these sets.

\step{Synchronizing the decisions}
Below any strengthening of $p$ construct $p^*$ by fusion. At step $j$
let $u$ be the current head of length $j$. Process all $s\le u$
in $P^j$ successively. Strengthen $s$ to $s'$ and the current tail
to a tail $t$ so that
\[
               (s',t)\forces \dot x=\tau_s
\]
for a name $\tau_s$ omitting $j$. Keep the strengthened tail and
restore $u$. Condition \eqref{smallhead} permits bounds throughout.
The final tail of $p^*$ from $j$ on extends each such $t$.

We claim that $a,b\le p^*$ differing on only finitely many coordinates
cannot force opposite decisions about $\alpha\in\dot x$. If the only
difference is at $j$, use the task for their common head $s$ at $j$.
Replace it by the same $s'$ in both. The resulting conditions force
$\dot x=\tau_s$ and agree off $j$. For a statement about $\tau_s$
their restrictions off $j$ already force the respective decisions,
a contradiction.

Induct on the number of differences. Suppose $a$ forces membership,
$b$ forces nonmembership, and they differ at $n+1$ coordinates.
Replace $a(j)$ by $b(j)$ at one difference $j$, and extend the
result to $c$ deciding membership. If $c$ forces nonmembership,
put $a(j)$ back into $c$. This extends $a$ and contradicts the
one-coordinate case. If $c$ forces membership, replace its entries
at the other $n$ differences by those of $b$. This extends $b$ and
contradicts the induction hypothesis.

\step{Reading the set from the reduced generic}
By density take such a $p^*$ in $G$. Then
\[
 x=\{\alpha<\beta:\exists a\le p^*\
              ([a]\in d\ \land\ a\forces\check\alpha\in\dot x)\}.
\]
Indeed a true instance has a witness in $G$. Otherwise a witness $a$
on the right and a contrary decision by $b\in G$ below $p^*$
have a common reduced refinement. Use a representative off the
finite set of exceptions and keep $a,b$ respectively on that set.
The resulting extensions contradict the claim. The displayed
definition is in $K$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:sparse}]
The preservation statements follow from Lemma~\ref{l:card}.
Every selected $h_j$ is new over $K$ by product independence and
has all proper restrictions in $W$ by closure of $Q_j$ there.
Now let $f$ in the selected extension have all proper restrictions in
$K$ and regular length outside $\{\kappa_j:j\in J\}$. By
Lemma~\ref{l:omit}, $f\in N_j$ for $j\in J$. For
$j\notin J$ the selected sequence itself belongs to $N_j$, since
$J\in K\subseteq N_j$ and all the coordinate generics other than
$h_j$ are available there. Thus the function belongs to all $N_j$.
Apply Lemma~\ref{l:inter} to its ordinal code. The empty product is
trivial.

Over $K$ use the complete subalgebra generated by the
Boolean values of the bits of the selected sequence in $\RO(U)$.
The intermediate model theorem and its single-set version
\cite[Corollary 15.42 and Lemma 15.43]{Jech} identify its extension
with the displayed model. A generic for this subalgebra can be
completed to a quotient generic and hence to a $P$-generic inducing
$d$. The argument therefore applies even for $J$ new over $W$ and
to every generic for the indicated order.

A final Cohen real is fresh at $\omega$. At any larger regular length,
the small factor argument of Lemma~\ref{l:omit} puts a function with
all its proper initial segments in $K$ in the preceding extension.
The countable forcing preserves cardinals, cofinalities and GCH by
the chain condition and the usual count of nice names.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:negative} and the assertion about Question 4.28]
Take $\xi=\omega$ and $\kappa_n=\aleph_{n+1}$. All finite heads
satisfy \eqref{smallhead}. In $K$ select the desired uncountable
lengths and add a real exactly when $\omega$ is requested.

For the longer version, take $\xi=\chi$ and
$\kappa_j=\aleph_{j+1}$ for $j<\omega$ and
$\kappa_j=\aleph_{j+2}$ for $\omega\le j<\chi$, where $\chi$ is the least
inaccessible of $W$. At a nonzero limit $j$ we have
$|P^j|\le 2^{\aleph_j}=\aleph_{j+1}<\kappa_j$.
Successor stages satisfy \eqref{smallhead} by GCH and the preceding
bound. The least inaccessible is unchanged by Lemma~\ref{l:card}.
The combined list contains both lists in Theorem~\ref{main:negative}.
Since the full product is countably closed, no intermediate extension
adds countable ordinal sequences over $W$, hence none adds them over
$K$ either. This also applies to the countable construction before the
optional real is added. The full list is unbounded in $\chi$ and misses, for example, the
unbounded set of successors of infinite limit cardinals below $\chi$.
This argument gives no prescription at a limit index where
$\kappa_j=\Sigma_j^+$ and $|P^j|=\Sigma_j^+$.
\end{proof}

\section{The least intermediate ground}\label{sec:ground}

In this section let $\xi=\omega$, $\Lambda=\sup_n\kappa_n$ and
$\chi=\Lambda^+$. The finite heads satisfy \eqref{smallhead}.
The full product adds a Cohen subset of $\chi$ over $W$ by
\cite{Sh}, in the form of \cite[Corollary 4.21]{FKW}.
Theorem~\ref{t:sparse} shows that all functions fresh at $\chi$
over $W$ are already in $K$, since otherwise they would remain
fresh over $K$. We next identify one that generates $K$.

\begin{lem}[Scales]\label{lem:scale}
Let $\Lambda$ be singular of cofinality $\delta$ with
$2^\Lambda=\Lambda^+$. For regular cardinals
$\langle\kappa_i:i<\delta\rangle$ strictly increasing to $\Lambda$
there is a scale, that is, a sequence
$\langle f_\alpha:\alpha<\Lambda^+\rangle$ in $\prod_i\kappa_i$
strictly increasing and cofinal for eventual strict inequality $<^*$.
\end{lem}
\begin{proof}
The product has size at most $2^\Lambda$. Any nonempty family of size
at most $\Lambda$ can be enumerated as $\langle u_\nu:\nu<\Lambda\rangle$
with repetitions. For all sufficiently large $i$ we have
$\delta<\kappa_i$, so $\sigma_i=\sup_{j<i}\kappa_j<\kappa_i$ by
regularity. Use the bound $\sup_{\nu<\sigma_i}(u_\nu(i)+1)$ there
and zero on the initial part. It strictly dominates every member
eventually. Enumerate the product in $\Lambda^+$ steps, dominating
the present entry and all preceding choices at each step.
\end{proof}

\begin{main}\label{t:canonical}
Among the intermediate models of $\ZFC$ between $W$ and $B=W[G]$,
the model $K$ is both
\begin{enumerate}
\item the largest adding no new ordinal sequences of length
$<\Lambda$ over $W$, and
\item the least $M$ with $\chi\notin\Fr(M,B)$.
\end{enumerate}
For any ground scale as in Lemma~\ref{lem:scale}, the function
\[
  F(\alpha)=[\langle h_n\res f_\alpha(n):n<\omega\rangle]_{\fin}
                                   \qquad(\alpha<\chi)
\]
generates $K$ over $W$ and is fresh over $W$ after ordinal coding.
For $W\subseteq M\subsetneq K$ one has
$\Fr(M,B)=\{\kappa_n:n<\omega\}\cup\{\chi\}$.
\end{main}

\begin{proof}
Deleting a finite head leaves the reduced filter unchanged.
Thus $K\subseteq W[G_{\ge m}]$ for every $m$. Closure of these tails
gives agreement of $W,K$ on all sequences of ordinals of length
$<\Lambda$. It gives agreement also at $\Lambda$ by taking the
countable list of restrictions to the $\kappa_n$, coding each old
restriction by an ordinal in a ground enumeration with a fixed
bound on the range.

Suppose $M$ adds no ordinal sequences of length $<\Lambda$ over $W$. For a set of
ordinals $x\in M$ and $m\ge1$ put $N=W[G_{\ge m}]$. If $x\notin N$,
take a name for $x$ over $N$ and a condition $p$ in the head generic
forcing that it differs from every subset in $N$ of a fixed ordinal
containing $x$. For each $s\le p$ in the head, choose in $N$ a position
$\alpha_s$ at which $s$ does not decide membership. The set
$a=\{\alpha_s:s\le p\}$ has size at most $\kappa_{m-1}$, so it
belongs to $W$ by tail closure. Its enumeration shows $x\cap a\in W$
by the assumption on $M$. A generic condition $s\le p$ deciding
this intersection now decides membership at $\alpha_s$, a contradiction.
Thus $x$ belongs to every such $N$ and hence to every $N_j$.
Lemma~\ref{l:inter} puts $x$ in $K$. Coding sets by sets of ordinals
gives $M\subseteq K$.

For (2), code $d$ by a subset of $\chi$ using a ground enumeration
of $D$, since $|P|\le 2^\Lambda=\chi$. All proper initial segments
of this code are in $W$. If $K\nsubseteq M$ then $d\notin M$, so
the code is fresh over $M$. Omission over $K$ follows from
Theorem~\ref{t:sparse}.

For the assertion about $F$, each tuple of restrictions is in $W$
by countable closure of $P$ and belongs to $G$ by compatibility
with every member of $G$. Its class is the unique member of $d$
represented by a tuple with domains $f_\alpha(n)$, since two such
tuples must agree eventually. Conversely these classes generate $d$.
For $p\in G$ choose $f_\alpha$ eventually above
$n\mapsto\sup\{\xi+1:\xi\in\dom p(n)\}$. Then $F(\alpha)\le[p]$.
Thus $K=W[F]$. Splitting at one unused position in every coordinate
shows that $D$ is atomless, so $d$ is new. The coded $F$ is fresh
by agreement through length $\Lambda$.

Finally if $M\subsetneq K$, the spectra over $M$ and $K$ agree
below $\Lambda$ by that same agreement, and the code for $d$ supplies
$\chi$. Above $\chi$ the remaining forcing over $M$ has density
at most $\chi$ by the intermediate model theorem, using the images
of the original product conditions in the quotient. Apply the
small factor argument of Lemma~\ref{l:omit}.
\end{proof}

\subsection{The generic tower}

The connection with Section~\ref{sec:tower} can now be made explicit.
In $K$, choose representatives $p_\alpha$ of $F(\alpha)$ with the
prescribed domains. They form a $\le^*$-decreasing sequence cofinal
downwards in $d$. Hence
\[
          U=\{p\in P:(\exists\alpha<\chi)\ p_\alpha\le^*p\}.
\]
All the product tuples here are ground tuples since $K$ and $W$
agree on sequences of length at most $\Lambda$. If initial segments
are preferred, intersect $U$ with the product of the string orders.
This is dense by extending a sufficiently late representative on
a finite head. Each tail $U[m]$ adds no sequences of length less than
$\kappa_m$. Indeed, it gives over $K$ the tail extension
$W[G_{\ge m}]$, which has no such new sequences over $W$. The reduced
filter is already obtained from that tail, and the head is a free factor.

The chain condition of the quotient is stated in
\cite[Lemma 3.1(b)]{GM}. We include a proof because we also use the
chain condition after taking finite powers.

\begin{prop}\label{p:genericcc}
In $K$, $U^a$ is $\chi$-c.c. for $0<a<\omega$.
\end{prop}
\begin{proof}
By Lemma~\ref{l:power} it suffices to treat $a=1$. In $W$ the map
$p\mapsto([p],\check p)$ presents $P$ densely in $D*\dot U$.
Indeed, decide the quotient condition and then repair a representative
of a common reduced refinement at the finitely many exceptional
coordinates. Under this presentation we will bound the possible
values of any quotient name for an ordinal after strengthening just
the reduced condition.

Take a $D$-name for a $U$-name for an ordinal, totalized by a default
value. Starting with any $p\in P$, construct a decreasing sequence of
product conditions, freezing the first $m$ coordinates at round $m$,
for $m=1,2,\ldots$. At round $m$ process \emph{every} $s\in P^m$,
including heads incompatible with the frozen one. Attach the current
tail to $s$ and strengthen the result in $P$ to decide the two-step
name. Record the strengthened head and the value. Retain the
strengthened tail, keeping the frozen head unchanged.
Since $|P^m|<\kappa_m$, tail bounds exist throughout the round.
Stabilization gives a final product condition $p^*\le p$.
The set $A$ of recorded ordinals has size at most $\Lambda$.

If $q$ decides the name and $[q]\le[p^*]$, choose $m$ so that
$q$ extends $p^*$ on $[m,\omega)$. At the task for $q\res m$ the
recorded head extends this head, and the tail of $q$ extends the
recorded tail. Combining the recorded head with the tail of $q$
forces the two decisions to agree. Thus $[p^*]$ forces that all
possible quotient values lie in $A$. If a reduced condition forced
an antichain of size $\chi$ in $U$, apply this argument below it to
the index of the member met by the quotient generic, with a default
if none is met. Every index is possible, contradicting $|A|<\chi$
and Lemma~\ref{l:card}.
\end{proof}

\section{Coherent restrictions and the square}\label{sec:thread}

Return to an arbitrary ground $V$. Fix $\Lambda$ singular,
$\delta=\cf(\Lambda)$ and $\chi=\Lambda^+$ in $V$, and assume
$2^\Lambda=\chi$. We isolate what the preceding model contributes
to any counterexample that adds no $\delta$-sequences.

\begin{defn}\label{def:rows}
Let $\langle\kappa_i:i<\delta\rangle$ and
$\langle f_\alpha:\alpha<\chi\rangle$ be as in Lemma~\ref{lem:scale}.
For a nonzero ordinal $\eta$, a \emph{coherent family} consists of
rows $u_\alpha=\langle u_\alpha(i):i<\delta\rangle$, $\alpha<\chi$,
where $u_\alpha(i):f_\alpha(i)\to\eta$ and for $\beta<\alpha$
\[
       u_\alpha(i)\res f_\beta(i)=u_\beta(i)
                          \quad\text{for all sufficiently large }i.
\]
We identify rows that agree off a bounded set of indices. The
sequence of their classes is the \emph{thread}. A \emph{uniformization}
is a sequence $b=\langle b_i:i<\delta\rangle$ of functions
$b_i:\kappa_i\to\eta$ such that for every $\alpha<\chi$,
\begin{equation}\label{eq:unif}
       b_i\res f_\alpha(i)=u_\alpha(i)
                          \quad\text{for all sufficiently large }i .
\end{equation}
The cutoff may depend on $\alpha$.
\end{defn}

\begin{lem}\label{l:thread}
Suppose $\PP$ adds no new $\delta$-sequences of ordinals. If closure
at $\Lambda$ fails in a $\PP$-extension, then there is a coherent
family in $V$ with no uniformization in $V$ but with a uniformization
in that extension consisting entirely of fresh functions.
\end{lem}
\begin{proof}
Choose fresh functions $h_i$ at regular lengths $\kappa_i$ strictly
increasing to $\Lambda$. Such a list of lengths can be chosen by
following a ground cofinal sequence. At stage $i<\delta$ the earlier choices are
bounded in $\Lambda$, since any shorter cofinal sequence would itself
be old. The resulting list belongs to $V$ by the hypothesis on $\PP$. Choose a ground scale and a nonzero ordinal
$\eta$ bounding all values of the functions. Put
\[
  T_i=\bigcup_{\xi<\kappa_i}({}^{\xi}\eta)^V,\qquad
  T=\Bigl(\prod_{i<\delta}T_i\Bigr)^V,\qquad
  F(\alpha)=[\langle h_i\res f_\alpha(i):i<\delta\rangle]_{\rm bd}.
\]
Each restriction is old. The row is old as well by coding its entries
with ordinals, so the classes are taken in the fixed ground quotient
of $T$ by agreement off a bounded set.

From a representative of $F(\alpha)$ and the scale, recover each
$F(\beta)$ for $\beta<\alpha$ by restriction to the lengths $f_\beta(i)$,
inserting the empty function at the bounded set of short entries.
Consequently all proper initial segments of $F$ are old.
After ordinal coding, omission of $\chi$ implies $F\in V$. Choose
representatives $u_\alpha$ in $V$ with domains exactly $f_\alpha(i)$
at all indices. They are coherent and the $h_i$ uniformize them.

If $b\in V$ were a uniformization, define
$e(i)=\min\{\xi<\kappa_i:b_i(\xi)\ne h_i(\xi)\}$.
Every entry exists by freshness. The sequence $e$ belongs to $V$,
so some $f_\alpha$ eventually exceeds it. This contradicts
\eqref{eq:unif} for $b$ and for the $h_i$.
\end{proof}

The comparison of two uniformizations is related to the preservation
argument of Bergfalk and Lambie-Hanson
\cite[Lemma 3.10 and Corollary 3.11]{BLH}. Their families are
indexed by initial segments of one ordinal with finite errors.
Here errors are bounded sets of coordinates, each carrying a function
of its own length. The scale converts a disagreement into a bound
in a product.

\begin{proof}[Proof of Theorem~\ref{main:square}]
Fix names for the fresh functions with a common bound on their values
from the ranks of the names. Choose the scale of Lemma~\ref{lem:scale}. The proof of Lemma~\ref{l:thread} gives
a name for an old thread. Strengthen any condition to a $p$ deciding
that entire thread. In the product below $(p,p)$ write $h_i^0,h_i^1$
for the two realizations.

For each $i$ the two functions differ. Indeed if a pair forced equality,
any two extensions of its first component deciding the value at a
fixed argument would give the same answer by comparison with a decision
on the second side. Hence the first component would decide the entire
function in $V$. Let
\[
          g(i)=\min\{\xi<\kappa_i:h_i^0(\xi)\ne h_i^1(\xi)\}.
\]
For each $\alpha$, agreement with the common row implies
$g(i)\ge f_\alpha(i)$ eventually. Strict cofinality of the ground
scale gives the conclusion even if the square changes cofinalities.

If $a\subseteq\Lambda$ is in $V$ with $|a|^V<\Lambda$, the function
$i\mapsto\sup(a\cap\kappa_i)$ belongs to the ground product on a
tail by regularity. Extend by zero on the initial part. Its eventual
domination shows $\ran g\nsubseteq a$.

If $0^\#$ is absent it remains absent after set forcing. For example,
the characterization by a well-founded remarkable Ehrenfeucht--Mostowski
set is absolute \cite[Lemma 18.19]{Jech}. Two independent generics below
a condition forcing existence would give the same real by uniqueness
in the joint extension. The preceding two-coordinate argument would
put this real in $V$, where it would still satisfy the characterization.
In the square extension apply Jensen's covering theorem
\cite[Theorem 18.30]{Jech} to $X=\ran g\cup\delta\cup\omega_1$.
There is $Y\in L$ covering $X$ with $|Y|=|X|$. Since
$Y\cap\Lambda\in V$ has ground size $\Lambda$, its ground bijection
with $\Lambda$ persists. This proves the claimed bound.
\end{proof}

\begin{cor}\label{c:square}
Let $\PP$ add no new $\delta$-sequences of ordinals and set
$\mu=\max\{\delta,\aleph_1\}$ in $V$. Each of the following suffices
for closure at $\Lambda$.
\begin{enumerate}
\item $\PP^2$ adds no new $\delta$-sequences of ordinals.
\item $0^\#$ does not exist and $\PP^2$ preserves $\aleph_1$ and $\mu^+$.
\item $\delta=\omega$ and $\PP^2$ is proper.
\end{enumerate}
\end{cor}
\begin{proof}
Below a condition forcing a counterexample, decide the old cofinal
list of fresh lengths as in Lemma~\ref{l:thread}. Apply
Theorem~\ref{main:square} to this cone. In (1) the new function
would strictly eventually dominate itself. In (2) preservation of
$\aleph_1$ makes the upper bound at most $|\mu|$. This collapses
$\mu^+<\Lambda$, a contradiction. In (3) properness covers the
countable range of $g$ by a countable ground set. Indeed take a
countable elementary submodel of a sufficiently large $H_\tau$
containing the forcing, condition and name, and a master condition
for it. The dense sets deciding each entry belong to the submodel,
so the master condition forces all entries into its intersection
with $\Lambda$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:positive}(1)]
Each factor inherits the absence of new $\delta$-sequences from the
square. Apply Corollary~\ref{c:square}(1). The stated closure of
descending sequences passes to the square and suffices to decide a
$\delta$-sequence by successive decisions and a final lower bound.
\end{proof}

\begin{rem}
Over $L$, if a forcing adds no new countable ordinal sequences and
violates closure at $\aleph_\omega$, its square collapses $\aleph_1$
or $\aleph_2$ below some condition. The conclusion concerns
a cone. Independently chosen conditions need not decide the same thread.
\end{rem}

\section{Compactness and uniformization}\label{sec:compact}

We prove the remaining parts of Theorem~\ref{main:positive}.
We adapt the embedding method of
\cite[Theorems 3.9 and 3.12]{BLH}, to the families of
Definition~\ref{def:rows}. We include the descent step since the
domains vary along the scale.

\begin{lem}\label{l:uf}
If $\chi$ carries a uniform $\delta^+$-complete ultrafilter, every
coherent family of Definition~\ref{def:rows} has a uniformization.
\end{lem}
\begin{proof}
Let $\mathcal U$ be the ultrafilter. For each $\beta<\chi$ and
$\alpha>\beta$, let $m(\beta,\alpha)<\delta$ be the first cutoff
beyond which $f_\beta(i)<f_\alpha(i)$ and
$u_\alpha(i)\res f_\beta(i)=u_\beta(i)$.
Uniformity puts each final segment in $\mathcal U$. By completeness
there is $m_\beta<\delta$ such that
$\{\alpha>\beta:m(\beta,\alpha)=m_\beta\}\in\mathcal U$.
For $\xi<\kappa_i$ let $b_i(\xi)$ be the unique $v<\eta$, if any, with
\[
 \{\alpha<\chi:\xi<f_\alpha(i),\ u_\alpha(i)(\xi)=v\}\in\mathcal U,
\]
and zero otherwise. For $i\ge m_\beta$ and $\xi<f_\beta(i)$ the
displayed set contains the chosen large set for $v=u_\beta(i)(\xi)$.
This proves \eqref{eq:unif}. No completeness assumption on the
size of $\eta$ is needed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:positive}(2)]
Apply Lemmas~\ref{l:thread} and~\ref{l:uf}. If
$\delta<\kappa<\Lambda$ and $\kappa$ is strongly compact, extend the
filter of co-bounded subsets of the regular $\chi$ to a
$\kappa$-complete ultrafilter.
\end{proof}

An embedding will supply a uniformization in a further extension.
There is no reason for its individual functions to be fresh. The next
lemma separates the coordinates which are new from those already
available, so that comparison of the two generics is only used where
it gives an actual disagreement.

\begin{lem}[Descent]\label{l:descend}
Suppose a coherent family and its scale belong to $V$. If
$\QQ^2$ adds no new $\delta$-sequences of ordinals, a uniformization
in a $\QQ$-extension implies a uniformization in $V$.
\end{lem}
\begin{proof}
Work below a condition forcing that $\dot b$ uniformizes the family.
Since $\QQ$ adds no $\delta$-sequences, strengthen to decide
\[
       I=\{i<\delta:\dot b_i\notin({}^{\kappa_i}\eta)^V\}.
\]
If $I$ is bounded, replace the entries there by zero functions.
The new list consists of ground objects from a fixed ground set.
By ordinal coding it belongs to $V$, and it still uniformizes.

Otherwise take two independent generics below the strengthened
condition. For every $i\in I$ the two interpretations differ, by
the equality argument in Theorem~\ref{main:square}. Their first
disagreements on $I$, extended by zero elsewhere, form a ground
function $g$ by the hypothesis on $\QQ^2$. Choose $f_\beta$ strictly
eventually above $g$. On a tail of the unbounded set $I$, both
interpretations agree with $u_\beta(i)$ below $f_\beta(i)$, contradicting
the definition of $g$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:positive}(3)]
Fix $1\le n<\omega$. Work in $W\models\ZFC+\GCH$ with $\kappa$
strongly compact, put $\nu=\aleph_n^W$, and force with
$\mathbb L=\Coll(\nu,{<}\kappa)$ using conditions of size less than
$\nu$. Write $V=W[G]$. We will lift a different embedding for each
successor $\Lambda^+$ under consideration. The point of the collapse
is that each lifting forcing has a square to which
Lemma~\ref{l:descend} applies.

The collapse is $<\nu$-closed, has size $\kappa$, and is
$\kappa$-c.c. by the $\Delta$-system argument at the inaccessible
$\kappa$. Thus $\kappa=\nu^+$ in $V$. No subsets of cardinals
smaller than $\nu$ are added. There are at most $\kappa$ nice names for
subsets of $\nu$, by the chain condition and $\kappa^{<\kappa}=\kappa$
in $W$. At and above $\kappa$ the size bound and GCH in $W$ give GCH.

In $V$ fix any singular $\Lambda$ of cofinality $\delta<\nu$.
Every singular cardinal in $V$ is above $\kappa$ since $n$ is finite.
Thus $\chi=\Lambda^+$ is regular in $W$ and exceeds $\kappa$.
In $W$ take an ultrapower $j:W\to M$ by a fine $\kappa$-complete
ultrafilter on $\Pow_\kappa(\chi)=\{a\subseteq\chi:|a|<\kappa\}$,
obtained by extending the filter generated by cones. The seed
$[\id]$ contains $j[\chi]$ and has $M$-size less than $j(\kappa)$.
Completeness fixes the ordinals below $\kappa$, so the seed witnesses
$j(\kappa)>\kappa$. By regularity of $j(\chi)$ in $M$,
\[
             \crit(j)=\kappa,\qquad \gamma=\sup j[\chi]<j(\chi).
\]
The ultrapower is closed under sequences of length less than $\kappa$
from $W$. Combine a sequence of representatives pointwise and use
that its length is fixed.

Factor $j(\mathbb L)$ at $\kappa$. The first factor is $\mathbb L$
by the closure of $M$. The second,
$\QQ=\Coll(\nu,[\kappa,j(\kappa)))^M$, is $<\nu$-closed in $V$.
Every sequence of its conditions of length less than $\nu$ in $V$
already belongs to $W$, by closure of $\mathbb L$, and then to $M$.
Thus the union of a descending such sequence is a condition in $M$.
If $H$ is $\QQ$-generic over $V$, the inclusion $j[G]\subseteq G*H$
gives a lift $k:V\to M[G*H]$ in $V[H]$, by evaluating images of names.

Fix in $V$ a family as in Definition~\ref{def:rows}. In $V[H]$ let
$v=k(\langle u_\alpha:\alpha<\chi\rangle)(\gamma)$. For $i<\delta$
and $\xi<\kappa_i$ put
\[
 b_i(\xi)=
 \begin{cases}
  \zeta &\text{if }v(i)(k(\xi))=k(\zeta)\text{ for some }\zeta<\eta,\\
  0 &\text{if undefined or outside }k[\eta].
 \end{cases}
\]
Restrictions of $k$ to the requisite ordinals are sets in $W$.
For each $\beta<\chi$ compare the rows at $k(\beta)$ and $\gamma$.
Since $k$ fixes $\delta$ pointwise and as an ordinal, there is a
cutoff $i_0<\delta$ such that for every $i\ge i_0$ and every
$\xi<f_\beta(i)$,
\[
 v(i)(k(\xi))=k(u_\beta(i)(\xi)).
\]
The same cutoff works for the entire restriction. Thus $b$ uniformizes
the family. Since $\delta<\nu$, the square of $\QQ$ adds no new
$\delta$-sequences in $V$. Lemma~\ref{l:descend} gives a uniformization
in $V$, so Lemma~\ref{l:thread} gives the desired closure. The initial
collapse was independent of $\Lambda$ and of the forcing being tested.
\end{proof}

\section{The square of the quotient and the density bound}\label{sec:sharp}

Return to the countable product of Section~\ref{sec:ground}. In $K$
the forcing $U$ adds no new countable sequences of ordinals, since
even $W[G]$ has none over $W$. By Theorem~\ref{t:sparse} it witnesses
failure of closure at $\Lambda$. We can calculate the collapse by
its square directly.

\begin{prop}\label{p:collapse}
The square of the quotient in $K$ makes $\Lambda$ countable.
So does the square of the order in Theorem~\ref{t:tower}(1) over $V$.
Both squares preserve all cardinals at and above $\Lambda^+$.
\end{prop}
\begin{proof}
The chain condition follows from Proposition~\ref{p:genericcc}
and Lemmas~\ref{l:power} and~\ref{l:cc}, respectively. In either
ground choose $c_n:\kappa_n\to\kappa_n$ with every fiber unbounded.
Let $h_n^0,h_n^1$ be the two Cohen functions at $n$ and put
\[
        g(n)=\min\{\xi<\kappa_n:h_n^0(\xi)\ne h_n^1(\xi)\}.
\]
Each first disagreement exists by density, since a single coordinate may be changed freely. We show that
$n\mapsto c_n(g(n))$ maps $\omega$ onto $\Lambda$.

Given $(p,q)$ and $\alpha<\Lambda$, a common tower member eventually extends both conditions.
Thus $p(n),q(n)$ are compatible for all but finitely
many $n$. Choose such an $n$ with $\kappa_n>\alpha$ and take $\xi$
above both domains with $c_n(\xi)=\alpha$. Fill both functions
identically below $\xi$, using their union and zeros elsewhere.
Give them opposite values at $\xi$. The modified conditions still belong to the order and force $c_n(g(n))=\alpha$.
\end{proof}

\begin{cor}[A lower bound]\label{c:lower}
Assume GCH. If at some singular $\Lambda$ closure holds for all
cardinal-preserving forcings adding no new $\cf(\Lambda)$-sequences
of ordinals, then $L(\mathbb R)\models\AD$ and there is an inner
model with infinitely many Woodin cardinals.
\end{cor}
\begin{proof}
By Theorem~\ref{t:tower}(2), $\square_\Lambda$ fails. GCH makes
$\Lambda$ a strong limit, so Steel's theorem
\cite[Theorem 0.1]{Steel} gives determinacy in $L(\mathbb R)$.
Apply Woodin's theorem \cite[Theorem 33.16]{Jech} inside
$L(\mathbb R)$.
\end{proof}

\begin{cor}[Relative independence]\label{ind}
Let $\Phi$ assert closure at $\aleph_\omega$ for all cardinal-preserving
forcings adding no new countable sequences of ordinals. If
$\ZFC+\GCH$ with a strongly compact cardinal is consistent, then
$\Phi$ is independent of $\ZFC+\GCH$.
\end{cor}
\begin{proof}
Theorem~\ref{main:positive}(3) with $n=1$ gives the positive model. For the negative
model take $\kappa_n=\aleph_{n+1}$ in Theorem~\ref{t:sparse} and use
the entire $U$ over $K$. It adds no countable ordinal sequences and
has spectrum $\{\aleph_{n+1}:n<\omega\}$. This direction only needs
the consistency of $\ZFC$.
\end{proof}

The general density bound below explains why the realizing order
for an infinite set in Theorems~\ref{main:real} and~\ref{main:negative} cannot be made
smaller. We measure density in the positive part of the Boolean
completion.

\begin{thm}\label{t:density}
In $\ZFC$ let $\Lambda$ be singular with $\delta=\cf(\Lambda)$.
In any extension by a forcing of density at most $\Lambda$ in which
the fresh lengths are unbounded in $\Lambda$, one has
$|\Lambda|\le|\delta|$.
\end{thm}
\begin{proof}
Pass to a dense order of size at most $\Lambda$ and work below a
condition forcing unboundedness. To express this by sets, first
bound by one ordinal the ranges of a list of witnesses in the given
extension, then use the ground sets of functions and restrictions
with that bound in the forcing assertion. Write the order as an increasing
union of sets $P_i$ of size at most $\rho_i$, where the infinite
cardinals $\rho_i$ increase to $\Lambda$ for $i<\delta$.

Fix $i$. We construct a name $\dot d_i$ for an ordinal below $\rho_i$
such that every value is possible below every $p\in P_i$. Choose
a maximal antichain of conditions $a$ each fixing a regular
$\theta_a\in(\rho_i,\Lambda)$ and a name for a fresh function of
length $\theta_a$. Assign each $p\in P_i$ to one compatible $a$
and choose a common strengthening $p_a$. Work separately under
each $a$.

Below each assigned $p_a$ there is some level $\gamma<\theta_a$
at which at least $\rho_i$ distinct ground restrictions of the fresh
name are possible. To see this, order all possible restrictions by
extension. Every node has extensions to every higher level and has
two incompatible extensions, since otherwise a condition deciding
the node would decide a ground function. If all levels had size
$<\rho_i$, recursively choose $\rho_i$ increasing levels, at each
successor passing a split above every node of the preceding level.
Regularity of $\theta_a$ supplies the bounds at successors and
limits. Above all chosen levels, any one node has a distinct offshoot
for each earlier split along its branch. Extending these offshoots
to its level contradicts the assumed width. Compare
\cite[Lemma 2.7]{FKW}.

For each $a$ choose one common level above the bounds for its at most
$\rho_i$ assigned conditions. For every pair of an assigned condition
and a color below $\rho_i$, choose a possible node at that level,
with no repetitions. This is possible by recursion of length at most
$\rho_i$ since each condition admits at least $\rho_i$ nodes there.
Give the selected nodes their requested colors and all others a
default color. Under $a$ read the color of the realized restriction.
Mixing over the antichain gives $\dot d_i$.

Given $\alpha<\Lambda$ and a condition $p$, choose $i$ so large that
$p\in P_i$ and $\alpha<\rho_i$. A refinement forces $\dot d_i=\alpha$.
Thus the resulting list maps $\delta$ onto $\Lambda$.
\end{proof}

\begin{cor}
In Theorems~\ref{main:real} and~\ref{main:negative} the minimum density of a
cardinal-preserving forcing realizing any infinite subset of
$\{\aleph_n:n<\omega\}$ is $\aleph_{\omega+1}$.
\end{cor}
\begin{proof}
Theorem~\ref{t:density} gives the lower bound. Conversely
the tower order has size at most $\aleph_{\omega+1}$.
In the reduced construction use the subproduct on the first $\omega$
indices and its reduced filter. Even when the original list is longer,
the quotient factors over this block and its complement. Indeed, two
tuples agree modulo finite precisely when their restrictions to both
pieces do. The quotient on the first block has size at most
$\aleph_{\omega+1}$. A complete subalgebra has
a dense set of at most the same size by projecting a dense set.
The optional countable factor does not increase the bound.
\end{proof}

\subsection{Questions}
Corollary~\ref{c:lower} and Theorem~\ref{main:positive}(3) put the
restricted statement between two familiar large cardinal bounds.
The lower bound uses square at just one singular cardinal. The upper
bound supplies uniformizations simultaneously at many successors.

\begin{ques}
What is the exact consistency strength of $\ZFC+\GCH+\Phi$, where
$\Phi$ is the assertion in Corollary~\ref{ind}?
\end{ques}

Dropping the restriction on new countable sequences presents a
separate problem.

\begin{ques}
Is it consistent with GCH that closure at $\aleph_\omega$ holds for
all cardinal-preserving forcings, including those adding countable
sequences of ordinals?
\end{ques}

The second question concerns one singular limit in the original
conjecture. In Lemma~\ref{l:thread} a new countable sequence may
already occur in a single row of ground restrictions. In that case
omission of the successor does not place the thread in the ground.

\clearpage
\appendix
\section{The reduced product and Cohen forcing at the successor}\label{app}

In the setting of Section~\ref{sec:ground} the full extension contains
a Cohen generic at the successor, by Shelah's theorem \cite{Sh} in
the form of \cite[Corollary 4.21]{FKW}. Golshani and Mohammadpour
\cite[Theorem 1.3, version 3]{GM} also assert that the reduced
product is forcing equivalent to the Cohen order. Here $\simeq$ is understood in the sense of isomorphic Boolean completions.
We distinguish these assertions by a property of the Boolean completion. Each dense
subset of a positive cone in the completion of the reduced product
admits a descending sequence of length $\omega_1$ with no positive
lower bound. Cohen forcing at the successor has a dense subset closed
under such sequences.

\begin{thm}\label{t:nodense}
In $\ZFC$, let $\kappa_n$ be uncountable regular cardinals, $n<\omega$,
and let $D$ be the full product of $\Add(\kappa_n,1)$ modulo finite.
For every nonzero $b\in\RO(D)$, each dense subset of the positive
cone below $b$ contains a descending sequence of length $\omega_1$
with no positive lower bound in $\RO(D)$.
\end{thm}

\begin{proof}
Write $p\le^*q$ for coordinatewise extension off a finite set.
At a single coordinate incompatibility means disagreement at a common argument.
Using initial segments instead of arbitrary partial functions would give a
dense suborder, by extending each domain to an initial segment. The order $D$
is separative. Indeed, if $p\not\le^*q$, then at infinitely many
coordinates $p(n)$ can be extended to disagree with $q(n)$. Doing
this simultaneously gives an extension incompatible modulo finite
with $q$. We may thus identify $[p]$ with its image in $\RO(D)^+$.

Take $E$ dense below $b>0$. We interleave $e_\alpha\in E$
with actual product conditions $p_\alpha$ for $\alpha<\omega_1$, so that
\[
 [p_\beta]\le e_\beta\le [p_\alpha]\le e_\alpha
                      \qquad(\alpha<\beta).
\]
Our extra requirement is a finiteness condition as in
Hausdorff's gap construction. Compare \cite[condition (H)]{BC}.
For every $\beta<\omega_1$ and $k<\omega$ require that
\begin{equation}\tag{H}\label{haus}
 \{\alpha<\beta:\ p_\alpha(n)\text{ and }p_\beta(n)
                \text{ are compatible for every } n\ge k\}
 \quad\text{is finite}.
\end{equation}
For each $\alpha,n$ we also reserve a position $z_{\alpha,n}$ with
\[
 p_\alpha(n)(z_{\alpha,n})=0,\qquad
 z_{\alpha,n}\notin\bigcup_{\xi<\alpha}\dom p_\xi(n).
\]

At stage $\beta$ we first construct a tuple $r$ with
$r\le^*p_\alpha$ for all $\alpha<\beta$ satisfying \eqref{haus}
in place of $p_\beta$. At zero take any tuple $r$ with $[r]\le b$. At a successor
use the preceding tuple, which contributes at most one extra exception
at any cutoff. Once $r$ is found, take $e_\beta\in E$ below $[r]$,
then a tuple with class below $e_\beta$. Repair finitely many
coordinates so this tuple extends $r$ everywhere. In each coordinate
choose a position outside its domain and all previous domains, and
give it value zero. This is possible since $\beta$ is countable and
each $\kappa_n$ is uncountable regular. The resulting $p_\beta$
retains all the required disagreements.

Now let $\beta$ be a nonzero limit. Fix
$0=\gamma_0<\gamma_1<\cdots$ cofinal in $\beta$. Choose
$0=N_0<N_1<\cdots$ in $\omega$ such that
\[
 n\ge N_j,\ i<j\quad\Longrightarrow\quad
     p_{\gamma_j}(n)\supseteq p_{\gamma_i}(n).
\]
On $[N_j,N_{j+1})$ put $t(n)=p_{\gamma_j}(n)$. Thus $t$ extends
$p_{\gamma_j}$ throughout $[N_j,\omega)$ for each $j$ and is an
eventual lower bound for all earlier tuples.

For the block $I_j=(\gamma_j,\gamma_{j+1}]$ let $B_j$ consist of
those $\alpha\in I_j$ for which $p_\alpha$ has no disagreement with
$p_{\gamma_{j+1}}$ at any coordinate $n\ge N_{j+1}$. By \eqref{haus}
at $\gamma_{j+1}$ this set is finite, including the endpoint.
Extend $t(N_j)$ by putting
\[
             r(N_j)(z_{\alpha,N_j})=1\qquad(\alpha\in B_j).
\]
Leave all other entries unchanged. The positions are distinct and
unused in $t(N_j)=p_{\gamma_j}(N_j)$, since $\alpha>\gamma_j$.
For $\alpha\in I_j\setminus B_j$ a disagreement is already inherited
from $p_{\gamma_{j+1}}$ on the tail from $N_{j+1}$.

Fix $k$. Every block with $N_j\ge k$ now contributes no exceptions.
In each of the finitely many earlier blocks, apply \eqref{haus} at
$\gamma_{j+1}$ with cutoff $\max\{k,N_{j+1}\}$. All but finitely many
members of that block still disagree with $r$ beyond the cutoff.
The index zero adds at most one exception. This proves \eqref{haus}
for $r$ and completes the recursion.

Finally, if the $e_\alpha$ had a positive lower bound, take $[q]$
below it. Since $e_{\alpha+1}\le[p_\alpha]$, we have $q\le^*p_\alpha$
for every $\alpha$. On an uncountable set of indices $q$ extends all
these tuples from one fixed cutoff $k$ on. Choose a member $\beta$
of this set with infinitely many predecessors in it. All these
predecessors are exceptions in \eqref{haus} at $\beta,k$, a contradiction.
\end{proof}

\begin{cor}\label{cor:notcohen}
If $\Lambda=\sup_n\kappa_n$ is singular of countable cofinality,
then $D$ is not forcing equivalent to $\Add(\Lambda^+,1)$.
\end{cor}
\begin{proof}
The Cohen order has lower bounds for descending sequences of length
$\omega_1$ by union. Its image under a Boolean isomorphism would be
a dense subset forbidden by Theorem~\ref{t:nodense}.
\end{proof}

\begin{rem}
For a concrete instance of the hypotheses in \cite[Theorem 1.3]{GM},
take GCH and $\kappa_n=\aleph_{n+1}$. A scale exists by
Lemma~\ref{lem:scale}. The argument uses the Boolean completion since failure of closure of one
presentation alone would not disprove forcing equivalence. We draw no conclusion
here about the strategic game in \cite[Lemma 3.1(a)]{GM}.
\end{rem}

\begin{cor}\label{cor:strict}
In the notation of Section~\ref{sec:ground}, there is a subset of
$\chi=\Lambda^+$ in $B=W[G]$ which is Cohen generic over $W$.
Every such $c$ satisfies
\[
             W\subsetneq W[c]\subsetneq K,\qquad
             \Fr(W[c],B)=\{\kappa_n:n<\omega\}\cup\{\chi\}.
\]
\end{cor}
\begin{proof}
Existence follows from \cite{Sh} and \cite[Corollary 4.21]{FKW}. Each such $c$ is fresh
over $W$, since the Cohen order is $<\chi$-closed in $W$. Therefore
$c\in K$ by Theorem~\ref{t:sparse}.

Suppose $K=W[c]$. Write $\mathbb A=\RO(\Add(\chi,1))^W$ and
$\mathbb B=\RO(D)^W$. Let $H$ and $J$ be the Boolean generics
determined by $c$ and $d$. Choose a $\mathbb B$-name $\dot H$ for $H$
and an $\mathbb A$-name $\tau$ with $\tau^H=J$. Some $b\in J$ forces
that $\dot H$ is $\mathbb A$-generic over $W$ and that
$\tau^{\dot H}$ is the canonical $\mathbb B$-generic. For genericity
one uses the ground set of maximal antichains of $\mathbb A$.

The map $u\mapsto b\wedge\|\check u\in\dot H\|_{\mathbb B}$ is a
complete homomorphism from $\mathbb A$ to $\mathbb B\res b$, since
$\dot H$ meets every ground maximal antichain. It is onto. For each
$v\in\mathbb B$, the image of $\|\check v\in\tau\|_{\mathbb A}$
is $b\wedge v$ by the choice of $b$. The kernel is principal by
completeness. Restricting to the complement of its join gives an
isomorphism of a nonzero cone of $\mathbb A$ with $\mathbb B\res b$.

The actual Cohen conditions below the top of that cone form a dense
set closed under descending sequences of length $\omega_1$.
This contradicts Theorem~\ref{t:nodense} in the cone below $b$.
We conclude that $W[c]\subsetneq K$. In particular the code of $d$
used in Theorem~\ref{t:canonical} is still fresh at $\chi$ over
$W[c]$, and that theorem gives the entire spectrum.
\end{proof}

\end{document}